\documentclass[11pt,reqno]{amsart}
\usepackage[letterpaper,textwidth=6.18in,textheight=8.78in,centering,headsep=16pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,booktabs}
\usepackage{xcolor}
\usepackage{pict2e}
\IfFileExists{microtype.sty}{\usepackage[expansion=false]{microtype}}{}
\definecolor{navy}{gray}{0}
\definecolor{teal}{gray}{.04}
\definecolor{rust}{gray}{.5}
\definecolor{grid}{gray}{.8}
\usepackage[unicode,pdfencoding=auto,bookmarksnumbered,
 colorlinks=true,linkcolor=navy,citecolor=navy,urlcolor=teal]{hyperref}
\hypersetup{pdfauthor={Kevin Cui},pdflang={en-US},pdfdisplaydoctitle=true}
\ifdefined\pdfgentounicode
  \input{glyphtounicode}
\fi
\allowdisplaybreaks[1]
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\newcommand{\ax}[1]{\href{https://arxiv.org/abs/#1}{arXiv:\nolinkurl{#1}}}
\newcommand{\E}{\mathbb E}
\newcommand{\R}{\mathbb R}

\newcommand{\Var}{\operatorname{Var}}
\newcommand{\TV}{\operatorname{TV}}
\newcommand{\TC}{\operatorname{TC}}
\newcommand{\cL}{\mathcal L}
\newcommand{\ceil}[1]{\lceil #1\rceil}

\newcommand{\dd}{\mathrm d}

\newcommand{\cW}{\mathcal W}

\newcommand{\cD}{\mathcal D}

\newcommand{\cX}{\mathcal X}

\newcommand{\one}{\mathbf 1}

\newcommand{\cost}{\mathsf C}

\newcommand{\norm}[1]{\lVert #1\rVert}

\newcommand{\price}{\mathsf R}

\newcommand{\arate}{\mathsf A}

\newcommand{\origtitle}{When R\'enyi Divergences Do Not Determine\\
the Cost of Distributed Sampling}
\hypersetup{pdftitle={When R\'enyi Divergences Do Not Determine the Cost of Distributed Sampling},
 pdfsubject={Preprint. Information theory and simulation with independent sources},
 pdfkeywords={Distributed sampling, R\'enyi divergence, strong converse, total correlation}}
\title[R\'enyi divergences and distributed sampling]{\origtitle}
\author{Kevin Cui}
\date{December 28, 2026}
\subjclass[2020]{Primary 94A17. Secondary 60F10, 60F05}
\keywords{Distributed sampling, R\'enyi divergence, strong converse, total correlation}
\begin{document}
\begin{abstract}
A selector observes independent proposals from a network and returns
one of them. Each proposal contains two copies of each requested
record, produced separately from complementary sets of independent
sources. We determine the exponential cost of approximating a target
of independent records with exact agreement between copies. The
answer depends on a convex function of the record rates, defined
by common functions and total correlation. One sequence of proposal
laws attains the optimal exponents for every product target on the
given alphabets and the minimum normalized forward R\'enyi divergence
at every positive order. Nevertheless, the entire limiting divergence
spectrum can fail to determine the cost at exponentially small error.
For a target of fourteen independent bits, moving one bit between
two cuts of three sources preserves the spectrum and changes the
optimal sampling cost. We give exact expressions for both costs.
A finite blocklength bound explains the loss of information in the
spectrum and yields a non-Gaussian second-order law when several
rate constraints are active.
\end{abstract}
\maketitle

\section{Introduction}\label{sec:intro}
Suppose two terminals have to produce the same random word
using disjoint sources of randomness. They cannot do this
reliably in a single attempt unless the word is almost constant.
A selector that sees a stream of attempts can wait for a suitable
one. How many attempts are needed if the selector must reproduce
the law of the word, including its rare values?

The question changes when several pairs of terminals use the same
sources. For example, let the sources be \(L_1,L_2,L_3\), mutually
independent. A first pair observes \(L_1\) and \((L_2,L_3)\),
respectively. The other two pairs are obtained by cycling the
indices. If each source supplies a fair bit, let one terminal of
each pair report its own bit and the other report the sum modulo
two of the other bits. All three pairs agree whenever the overall
parity is even. Conditional on this event only \emph{two} of the
three reported bits are independent. Two independent fair records
can therefore be delivered at a cost of one bit in the logarithm
of the mean number of attempts. A third independent record needs
additional randomness. Which groups of records dominate the cost
now depends on their distributions and on the required accuracy.

We study this problem with arbitrary block maps and a single
central selector. The selector can inspect the proposals and
choose one, but cannot edit any record. The network receives
no feedback and uses the same law on each attempt. This model
covers both rejection sampling with an expected budget and
selection among a fixed number of candidates. It separates the
cost of the proposals from the computation needed to implement
a selection rule.

\subsection{The question answered by the example}
Write \(P_n\) for the target on blocks of length \(n\), and let
\(\cL_n\) be the network's feasible proposal laws. All logarithms
are to base two. Two natural measures of difficulty are
\begin{align}
 b_\alpha&=\lim_{n\to\infty}\frac1n
       \inf_{Q\in\cL_n}D_\alpha(P_n\Vert Q),\label{eq:introb}\\
 \price(E)&=\lim_{n\to\infty}\frac1n\log
       c_n(2^{-nE}),\qquad E>0,\label{eq:intror}
\end{align}
where \(c_n(\delta)\) is the smallest expected number of proposals
for total variation error at most \(\delta\). In particular,
\(b_\infty\) gives the cost of exact rejection sampling.
Does knowing \emph{all} the numbers in \eqref{eq:introb} determine
\eqref{eq:intror}?

\begin{theorem}[One record changes the cost]\label{th:separation}
Take three sources and fourteen independent bits at each time.
Twelve have probability \(1/85\) of one. The other two are fair.
Place eight biased bits on the first singleton cut and one fair
bit on each of the other two cuts. In network I place all four
remaining biased bits on cut two. In network II move one of
these four bits to cut three. The target on the labeled outputs
is identical in both networks. For every \(0<\alpha\le\infty\)
the limits \(b_\alpha\) exist and agree. At \(E=73/100\), with
\(p=(84/85,1/85)\), the costs are
\begin{align}
 \price_{\rm I}(E)&=1+4H_{1/2}(p),\label{eq:pricei}\\
 \price_{\rm II}(E)&=1+6H_{2/3}(p).\label{eq:priceii}
\end{align}
Their difference is between \(0.011987219\) and \(0.011987220\)
bits per time step. The same rates hold for a fixed budget.
\end{theorem}

Here \(H_s\) denotes the R\'enyi entropy of order \(s\).
The cost difference in the theorem is exponential in blocklength
when measured in numbers of attempts. Equality in
\eqref{eq:introb} concerns normalized limits. The claim makes
no assertion of equality at a fixed blocklength.

The mechanism is a change in which constraint is active.
For these networks three constraints charge for individual cuts,
and one charges half the sum of all record rates. Optimizing a
R\'enyi divergence above order one prices the probability of a rare
type by a scalar multiplier. In network I one constraint loses
at every such price yet wins when the probability is constrained
directly. Section~\ref{sec:example} proves the comparison for
the entire continuum of orders. The proof uses a finite number
of inequalities between explicit real numbers.

\subsection{Contributions and context}
Our starting point is a finite blocklength bound. It replaces
each vector of empirical distributions by a uniform matching
problem with one alphabet size per record. The cost of that
problem is described by a single homogeneous convex function
\(\cost\). We construct a sequence of feasible proposal laws
that depends only on the alphabets and the source sets. It
achieves the optimal asymptotic costs simultaneously for all
product record laws, all orders and all error exponents. The
selector may depend on the target. The approximation in logarithmic
cost is sublinear for general source sets and logarithmic when
the rank bound of Section~\ref{sec:rank} is tight.

For small budgets the success exponent is recovered exactly
from orders below one. For exponentially small errors the
transform of the orders above one recovers the least concave
majorant of \(\price\). Theorem~\ref{th:separation} proves
that even adding the orders below one cannot in general recover
the missing values. We also give an explicit formula for every
order when all cuts are present and the record laws coincide.
At the fixed-error scale the same finite blocklength argument
gives a maximum of correlated normal variables and describes
the transition in R\'enyi order on a scale of \(n^{-1/2}\).

Selection of one out of independent samples has been studied
for fixed proposal and target laws by Block and Polyanskiy
\cite{BP}. A key quantity is the excess mass
\(\sum_x(P(x)-cQ(x))_+\), also used in resolvability
\cite{LCV}. Here the proposal itself is optimized over local
functions of independent sources and need not factor across
time. The central selection step distinguishes this problem from
generation by the network alone. Bounds on correlations in
independent-source networks have also been studied in classical
and quantum settings \cite{Fritz,Rosset,Renou}. Our inputs are classical,
and all randomness used by the local maps belongs to the
specified independent sources.

For a single cut the divergence optimization is the product
approximation studied by Lapidoth and Pfister \cite{LP}.
R\'enyi transforms of error exponents appear in composite
hypothesis testing \cite{TH,LPtest} and in smoothing
max-relative entropy \cite{LYH}. Lapidoth and Pfister
\cite{LPtest} already exhibited an exponent function distinct
from its Fenchel biconjugate in testing against independence.
The distinction here is operational and also concerns
identifiability. We give two networks with the same target and
the same \emph{entire} optimized limiting spectrum whose
selection costs differ. A single example of a nonconcave
function would only rule out one proposed inversion formula.

The equal-rate uniform matching problem arose in companion work
\cite{priorB} on proposals for nearly singular Gaussian targets.
The subset entropy constraints below extend the scalar
common-function formula there. We include their proof, specify a
single proposal sequence for all type classes and all partial
type classes needed here, and derive the sampling, spectral and
second-order results independently. A companion preprint
\cite{newA} applies the uniform matching method to Gaussian
targets approaching equality at different speeds. No Gaussian
approximation theorem is used here.

\section{Model and one-shot selection}\label{sec:model}
Use \([k]=\{1,\ldots,k\}\). Let \(m\ge2\) and fix \(k\)
nonempty proper subsets \(A_i\) of \([m]\). A cut consists of
\(A_i\) and its complement. Repetitions are allowed. The
\(m\) sources are independent random elements. In one attempt
the terminals output
\[
       U_i=f_i(L_{A_i}),\qquad V_i=g_i(L_{A_i^c})
                        \quad(i\in[k]).
\]
For blocklength \(n\), both words of pair \(i\) belong to
\(\cX_i^n\) for a finite alphabet \(\cX_i\). Any source can
supply additional independent coordinates, including private
coins for a terminal that observes it. The maps and input
laws may depend on \(n\). No global coin is available.
The set \(\cL_n\) consists of all resulting joint output laws.

A finite output space of cardinality \(h\) allows one to
restrict each source to at most \(h+1\) values, as in network
cardinality bounds \cite{Rosset}. Indeed, fixing the other
input laws expresses the output law as a barycenter in
\(\R^h\). Approximate by finite averages and reduce them to
\(h+1\) atoms by affine dependence. Do this successively for
each source, with arbitrarily small total error. At the stated
cardinalities there are only finitely many maps and the
probability simplices are compact. The limiting output is
therefore attainable. In particular \(\cL_n\) is compact.

On the target, \(U_i=V_i=W_i\) for all \(i\), where the
\(W_i\) are independent with laws \(p_i^{\otimes n}\).
Denote the matching output at \(w=(w_i)_i\) by
\(\Delta(w)\). Write \(Q(\Delta(w))\) for its probability,
without normalizing by the probability of agreement.
By data processing we may restrict the optimization for a
given target to the supports of the \(p_i\), mapping unused
letters to fixed supported letters. The same construction
on the full alphabets works for zero probabilities by ignoring
null types in the analysis.

For probability laws on a finite set and finite positive
order \(\alpha\ne1\), our convention is
\[
 D_\alpha(P\Vert Q)=
  \frac{\log\sum_{x:P(x)>0}P(x)^\alpha Q(x)^{1-\alpha}}
       {\alpha-1}
\]
with the usual extended values \cite{vEH}. We use relative
entropy \(D\) at order one and the logarithm of the largest
likelihood ratio at infinity. For a letter law \(p\), put
\[
 H_s(p)=\frac{\log\sum_a p(a)^s}{1-s},\qquad
 H_\infty(p)=-\log\max_a p(a),
\]
with \(H_1=H\) the Shannon entropy.

\subsection{A budget on the mean}
The selector sees independent draws from the \emph{same} \(Q\)
and may use private randomness. It stops at a positive stopping
time \(N\) and outputs one of the first \(N\) draws. The target
error is total variation, \(\TV(P,T)=\frac12\sum_x|P(x)-T(x)|\).
For \(c\ge1\) define
\begin{align}
 e(P,Q,c)&=\sum_x(P(x)-cQ(x))_+,\label{eq:excess}\\
 s(P,Q,c)&=1-e(P,Q,c)=\sum_x\min(P(x),cQ(x)).
\end{align}

\begin{lemma}[Selection with a mean budget]\label{lem:mean}
The smallest total variation error under \(\E N\le c\) is
\(e(P,Q,c)\). It is attained by a rule accepting or rejecting
each draw independently given its value.
\end{lemma}
\begin{proof}
The output law \(T\) satisfies
\[
 T(x)\le\sum_{j\ge1}\Pr(N\ge j,\ {\rm draw}\ j=x)
         =Q(x)\E N.
\]
Conversely every probability \(T\le cQ\) is attained by
accepting a draw \(x\) of positive proposal mass with probability
\(T(x)/(cQ(x))\). This has mean \(c\). The vector
\(\min(P,cQ)\) has total mass \(s(P,Q,c)\). Fill its deficit
from the unused capacity under \(cQ\), which suffices since
\(c\ge1\). No law dominated by \(cQ\) can have larger overlap
with \(P\).
\end{proof}

Set \(e_n(c)=\min_{Q\in\cL_n}e(P_n,Q,c)\),
\(s_n(c)=1-e_n(c)\), and
\(c_n(\delta)=\min\{c\ge1:e_n(c)\le\delta\}\).
These minima exist by compactness and the availability of
a proposal with full support. In particular
\[
   \log c_n(0)=B_{\infty,n},\quad
   B_{\alpha,n}=\inf_{Q\in\cL_n}D_\alpha(P_n\Vert Q).
\]

\subsection{A fixed number of draws}
Let \(e_n^{\rm fix}(M)\) be the analogous minimum for selection
among exactly \(M\) independent draws. Truncating the acceptance
rule and returning any observed draw on failure gives
\begin{align}
 e_n(M)&\le e_n^{\rm fix}(M)
                \le e_n(c)+\exp(-M/c),\label{eq:fix}\\
 1-e_n^{\rm fix}(M)&\ge(1-\exp(-M/c))s_n(c).\label{eq:fixs}
\end{align}
Indeed the conditional output law on acceptance before the
deadline is still the desired thinned law. For every fixed
\(E>0\), a factor \(O(n)\) in the number of draws makes
the truncation error smaller than \(2^{-nE}/2\).
We will use the continuity of the limiting rate to handle the
remaining factor two in the error. Exact selection with a
finite deterministic budget is different. If any mismatched
array has positive proposal mass, all \(M\) attempts can
mismatch. Almost sure agreement of each independent pair
would in turn force each record to be constant.

\section{The cost of uniform records}\label{sec:uniform}
For \(v\in\R_+^k\) and \(F\subseteq[k]\) write
\(v(F)=\sum_{i\in F}v_i\). Let \(Y=(Y_1,\ldots,Y_m)\)
have any finite joint law. The auxiliary variables here
\emph{may be dependent}. A common function \(Z_i\) of a cut
is a random variable determined almost surely both by
\(Y_{A_i}\) and by \(Y_{A_i^c}\). These are the common
parts of \cite{GK}, or functions of them. The total correlation
\cite{W} is
\(\TC(Y)=\sum_j H(Y_j)-H(Y)\).
Define
\begin{equation}
\begin{split}
 \cost(v)=\inf\{\,&a\TC(Y): a>0,\ Z_i\text{ common},\\
 & aH(Z_F)\ge v(F)\ \text{for all } F\subseteq[k]\}.
\end{split}\label{eq:cdef}
\end{equation}
The infimum ranges over finite alphabets of unrestricted size.
The dependence in \eqref{eq:cdef} is a device for pricing a
change of measure. The actual sources remain independent.

\begin{lemma}[Basic properties]\label{lem:support}
The function \(\cost\) is nondecreasing, positively homogeneous,
subadditive, and \(1\)-Lipschitz for the \(\ell_1\) norm.
Moreover
\begin{equation}
 \max_i v_i\le \cost(v)\le\sum_i v_i,\qquad
 \cost(v)=\max_{w\in\cW}w^\top v ,
 \label{eq:supp}
\end{equation}
where \(\cW\) is a compact convex subset of \([0,1]^k\),
closed under coordinatewise decrease within the orthant.
\end{lemma}
\begin{proof}
The first two properties follow directly from the definition.
To add witnesses with scales \(a,b\), at common scale \(1/N\)
take the independent product of \(\ceil{Na}\) copies of the
first and \(\ceil{Nb}\) of the second. Send \(N\) to infinity.
Each \(H(Z_i)\) is bounded by the mutual information across
its cut, itself bounded by \(\TC(Y)\). For the reverse bound
one bit of a single record can be copied to one source on
either side at a cost of one bit of total correlation.
Use homogeneity and subadditivity. These bounds imply the
Lipschitz property. Extend \(\cost\) to \(\R^k\) as
\(\cost(v_+)\). The support representation for a finite
sublinear function gives \eqref{eq:supp}, taking all linear
minorants. Testing the positive and negative coordinate
directions gives the stated box, and the orthant definition
gives downward closure.
\end{proof}

\subsection{A change of measure}
For any probability \(S\) on matching words regard \(S\) also
as a law on the output arrays. Put \(u_i=H_S(W_i\mid W_{<i})\)
in a fixed order. Then for every feasible proposal
\begin{equation}
                    D(S\Vert Q)\ge\cost(u).
 \label{eq:tilt}
\end{equation}
It suffices to consider finite divergence. Multiply the product
input law of \(Q\) by \(S(x)/Q(x)\) at output \(x\). The new
input law has relative entropy \(D(S\Vert Q)\) from the
product law, at least its total correlation by the chain rule.
Under this law the records are common functions since all
pairs match. Finally \(u(F)\le H_S(W_F)\) by conditioning.
This proves \eqref{eq:tilt}, with no independence requirement
on the words under \(S\).

\subsection{Assigning mass to every matching array}
The following bound is pointwise. A bound on the total
probability of agreement would not control either exact
selection or the higher orders of divergence.
\begin{lemma}[Uniform matching]\label{lem:uniform}
Fix a finite \(K_0>0\). For all integers
\(1\le M_i\le 2^{nK_0}\), put \(z_i=\log M_i\).
There is a feasible law on these record alphabets satisfying
\begin{equation}
 Q(\Delta(w))\ge
 \frac{2^{-\cost(z)-r_n}}{\prod_i M_i}
       \quad\text{for every }w ,
 \label{eq:point}
\end{equation}
where \(r_n=o(n)\) is uniform in the sizes. Conversely
\(D(U\Vert Q)\ge\cost(z)\) for independent uniform matching
records \(U\).
\end{lemma}
\begin{proof}
The converse is \eqref{eq:tilt}. First fix \(v\) and take
\(M_i=\ceil{2^{nv_i}}\). Omit indices with \(v_i=0\), restoring
constant labels at the end. The all-zero case is immediate.
Given \(\delta>0\), choose a witness in \eqref{eq:cdef}
with \(a\TC(Y)<\cost(v)+\delta\) and strict slack in every
nonempty subset constraint. This is possible by slightly
increasing the scale of a sufficiently close witness.
Write \(\nu\) for its joint law and
\(\mu=\bigotimes_j\nu_j\). In \(l=\ceil{na}\) copies under
\(\nu\), retain the tuples with
\begin{align*}
 \log(\dd\nu^l/\dd\mu^l)&\le n(\cost(v)+2\delta),\\
 -\log\Pr_\nu(Z_F^l=z_F^l)&\ge n(v(F)+\eta)
                           \quad (F\ne\emptyset)
\end{align*}
for some fixed sufficiently small \(\eta>0\). The latter
probabilities use all \(l\) copies. The retained mass \(b\)
tends to one by the law of large numbers. Let \(p'\) be the
resulting subprobability on the label strings and \(p'_F\)
its projections.

Independently for each record assign every possible string
independently to one of \(M_i\) equiprobable bins. Both
terminals of a record use the same fixed assignment once
chosen. For the resulting subprobability \(p''\) on the bins,
put \(M=\prod_i M_i\). The collision calculation underlying
random binning \cite{OSRB} gives
\begin{align}
 &\E\left[M\sum_w(p''(w)-b/M)^2\right]\notag\\
 &\qquad=\sum_{F\ne\emptyset}
       \left(\prod_{i\in F}(M_i-1)\right)\sum_z p'_F(z)^2=o(1).
 \label{eq:collision}
\end{align}
Indeed two strings equal at exactly the indices in \(J\)
collide with probability \(\prod_{i\notin J}M_i^{-1}\).
Multiply by \(M\) and expand
\(\prod_{i\in J}(1+(M_i-1))\). The empty term cancels
and the retained projected atom bounds give the limit.
By Cauchy--Schwarz there are fixed assignments for which
the sum of absolute errors tends to zero. At least half
the bin tuples then have mass at least \(1/(2M)\).

Now use the independent sources with law \(\mu^l\), extending
the local decoders arbitrarily off the support of \(\nu^l\).
The good tuples still occur with matching mass at least
\(2^{-n(\cost(v)+2\delta)}/(2M)\) each. A list of
\(L=1+\ceil{\log M}\) tuples of coordinate permutations covers
the whole output space by images of the good set. Independent
uniform permutations miss any fixed word with probability
at most \(2^{-L}\), so the union bound proves existence.
Each terminal guesses a list index with its own independent
coin. For each desired word, all \(2k\) guesses select a
particular covering index with probability \(L^{-2k}\).
This costs \(O(\log(n+1))\) bits and requires no common coin.

For uniformity take a fixed finite upper grid on \([0,K_0]^k\).
Round \(z/n\) up to this grid and map each larger label set
onto the requested one with fiber sizes differing by at most
one. Every normalized mass loses at most a factor \(2^k\).
The Lipschitz bound controls the rate change by the sum of
the grid spacings. Let the mesh and \(\delta\) tend to zero
after taking the upper limit in \(n\). This proves a uniform
\(r_n=o(n)\).
\end{proof}

\section{Rank and explicit network costs}\label{sec:rank}
Orient every cut so that its first side omits source \(m\).
For a nonempty set \(F\) of records let \(d(F)\) be the
real rank of their incidence rows. Let \(a(F)\) be the number
of distinct columns, including the zero column of source \(m\).
Define
\begin{equation}
 \ell(v)=\max_{F\ne\emptyset}\frac{v(F)}{a(F)-1},
 \qquad
 \tau(v)=\max_{F\ne\emptyset}\frac{v(F)}{d(F)}.
 \label{eq:rank}
\end{equation}

\begin{proposition}\label{prop:rank}
One has \(\ell\le\cost\le\tau\). In
\eqref{eq:point} one can replace \(\cost(z)+r_n\) by
\(\tau(z)+O(1)\), uniformly over the alphabet sizes. In
particular, the error \(r_n\) can be bounded by a constant
when \(\cost=\tau\).
\end{proposition}
\begin{proof}
Merge auxiliary source variables with the same column on
\(F\), obtaining \(a=a(F)\) blocks \(B_1,\ldots,B_a\).
This can only decrease total correlation. Each record in \(F\)
can be recovered after deleting any one block, using the side
of its cut that avoids that block. Hence, writing \(B\) for
the tuple,
\begin{align*}
 H(Z_F)&\le H(B)-\sum_j H(B_j\mid B_{-j})\\
       &=\sum_j H(B_{-j})-(a-1)H(B)\\
       &\le (a-1)\TC(B).
\end{align*}
The first inequality follows by conditioning on \(Z_F\) in the
chain rule for \(H(B\mid Z_F)\). This proves the lower bound.

For the other direction fix a prime \(p_0\) preserving the
nonzero minors of the incidence matrix. Introduce
\(b_i=\ceil{z_i/\log p_0}\) copies of row \(i\).
Edmonds' partition theorem \cite{Ed} partitions the copies
into \(L\) independent batches over this field with
\[
 L=\ceil{\max_{F\ne\emptyset}\frac{\sum_{i\in F}b_i}{d(F)}}
       \le \tau(z)/\log p_0+k+1 .
\]
In taking the maximum, including every copy of a selected
row cannot decrease the quotient. Empty inputs need no
batches. Within one batch every source supplies one independent
uniform field digit. Each first terminal reports its side's
sum, and the other reports the negative of the complementary
sum. The first reports are independent uniform digits by row
independence. The total sum is independent of them because
the last source occurs in none of the rows. When the total
is zero all pairs agree. Using independent batches therefore
costs \(L\log p_0\) bits for the pointwise mass bound.
Balanced rounding to the desired alphabets costs at most
\(k\) additional bits. Applying \eqref{eq:tilt} at sizes
\(\ceil{2^{nv_i}}\) and dividing by \(n\) proves
\(\cost(v)\le\tau(v)\).
\end{proof}

For all \(m\) singleton cuts, any \(m-1\) incidence rows are
independent and the entire set has rank \(m-1\). Thus
\begin{equation}
 \cost(v)=\max\bigg\{\max_i v_i,\ \frac{\sum_i v_i}{m-1}\bigg\}.
 \label{eq:singletons}
\end{equation}
With repeated records on a cut, its coordinate in
\eqref{eq:singletons} is the sum of their rates. This follows
by applying both sides of \eqref{eq:rank} to the repeated
rows. For \(m=3\), the pointwise scheme can use binary digits.
Pair digits from different cuts whenever possible, and send
single digits in the remaining batches. The minimum number
of batches for integer bit lengths \(b_1,b_2,b_3\) is
\(\max(\max_i b_i,\ceil{\sum_i b_i/2})\).

\section{One proposal for all type classes}\label{sec:types}
A type \(q=(q_1,\ldots,q_k)\) lists the empirical letter
distributions of the \(k\) words separately. Denote its
product of type classes by \(T_q\), identified with the
corresponding matching arrays. Set
\begin{align*}
 z_i(q)&=\log |T_{q_i}|,\qquad \pi_q=P_n(T_q),\\
 h(q)&=(H(q_i))_i,\qquad d(q)=\sum_i D(q_i\Vert p_i),\\
 L_q&=n\sum_i H(q_i)-\sum_i z_i(q).
\end{align*}
Write \(N_n\) for the number of type vectors and
\(B_n^0=(\sum_i|\cX_i|)\log(n+1)\). The elementary type
bounds \cite{CK} give
\begin{equation}
 \log N_n\le B_n^0,\quad 0\le L_q\le B_n^0,\quad
           -\log\pi_q=n d(q)+L_q .
 \label{eq:type}
\end{equation}
On \(T_q\) the target is uniform conditional on the type.
Ignore types with \(\pi_q=0\) in all sums over \(q\).

\begin{lemma}[Simultaneous allocation]\label{lem:alloc}
There exists \(Q_n^*\in\cL_n\), independent of \(p_i\), such
that for every \(q\) and every real vector \(0\le u\le z(q)\)
there are subsets \(S_i\subseteq T_{q_i}\) with
\(u_i-1\le \log|S_i|\le u_i\) and
\begin{equation}
 Q_n^*(\Delta(w))\ge
  \frac{2^{-\cost(u)-\kappa_n}}{\prod_i|S_i|}
                \qquad(w\in\textstyle\prod_i S_i).
 \label{eq:allocation}
\end{equation}
For \(u=z(q)\) one may take \(S_i=T_{q_i}\).
Here \(\kappa_n=o(n)\), and \(\kappa_n=O(\log(n+1))\)
if \(\cost=\tau\).
\end{lemma}
\begin{proof}
For each type class order its words once. Offer every initial
segment of size \(2^j\le |T_{q_i}|\) and the whole class.
There are polynomially many joint choices of types and
segments since \(k\) and the alphabets are fixed. Implement
Lemma~\ref{lem:uniform} independently for each choice on
separate coordinates of the sources. Have all terminals
guess a joint choice independently. The probability of any
prescribed common choice is at least inverse polynomial.
Rounding \(u_i\) down and using monotonicity proves
\eqref{eq:allocation}. Proposition~\ref{prop:rank} gives
the last assertion.
\end{proof}

The following three estimates apply at finite blocklength.
They control the divergence, the overlap and the error itself.
The distinction between the last two matters on opposite
sides of the threshold.

\subsection{A formula uniform in the order}
For \(t\ge0\) define
\begin{align}
 \cost_t(z)&=\min_{0\le u\le z}
             \{\cost(u)+t\norm{z-u}_1\}\notag\\
            &=\max_{\substack{w\in\cW\\w_i\le t}}w^\top z .
 \label{eq:ct}
\end{align}
To see the second identity, insert \eqref{eq:supp} and
interchange the minimum and maximum by the minimax theorem
\cite{Sion}. The minimum at fixed \(w\) replaces each weight
by \(\min(w_i,t)\). Use downward closure. Thus
\(\cost_t=\cost\) for \(t\ge1\).
Define \(t_\alpha=\alpha/(1-\alpha)\) below order one and
\(t_\alpha=1\) otherwise. Set
\[
  J_{\alpha,q}=\log\pi_q+\cost_{t_\alpha}(z(q)).
\]
For a finite random variable \(X\) let
\(\mathcal M_s(X)=s^{-1}\log\E 2^{sX}\), with
\(\mathcal M_0(X)=\E X\) and
\(\mathcal M_\infty(X)=\max\operatorname{supp}X\).

\begin{theorem}[Finite spectral bound]\label{th:spectral}
Under the random type \(q\) of \(P_n\), let
\(\Psi_{\alpha,n}=\mathcal M_{\alpha-1}(J_{\alpha,q})\).
Simultaneously for \(0<\alpha\le\infty\),
\begin{align}
  \Psi_{\alpha,n}\le B_{\alpha,n}
       &\le D_\alpha(P_n\Vert Q_n^*)\notag\\
       &\le\Psi_{\alpha,n}+\kappa_n+k .
 \label{eq:specfinite}
\end{align}
For every \(\alpha\ge1/2\) the random variable inside
\(\mathcal M_{\alpha-1}\) is the same.
\end{theorem}
\begin{proof}
Let \(U_q\) be uniform on \(T_q\). Relative entropy for a
uniform law on a type class is bounded below by
\(\cost(z(q))\) by \eqref{eq:tilt}, hence so is every higher
order. For \(0<\alpha<1\), the variational identity
\begin{equation}
 D_\alpha(U_q\Vert Q)=
 \min_{S\ll U_q}\{t_\alpha D(S\Vert U_q)+D(S\Vert Q)\}
 \label{eq:var}
\end{equation}
follows by normalizing \(U_q^\alpha Q^{1-\alpha}\).
If the supports do not meet, both sides are infinite.
For \(u_i=H_S(W_i\mid W_{<i})\) the first divergence on
the right is \(\norm{z(q)-u}_1\). Use \eqref{eq:tilt} on
the other one. This proves the lower bound
\(\cost_{t_\alpha}(z(q))\) at all orders.

For \(\alpha\ge1/2\), use the whole type class in
\eqref{eq:allocation}, bounding even the maximum divergence
by \(\cost(z(q))+\kappa_n\).
For \(\alpha<1/2\), use the minimizing \(u\) in \eqref{eq:ct}
and take \(S\) uniform on the resulting product of segments.
Rounding costs at most \(k t_\alpha\le k\) in \eqref{eq:var}.
Finally, for every proposal,
\begin{equation}
 D_\alpha(P_n\Vert Q)=
 \mathcal M_{\alpha-1}\big(\log\pi_q+D_\alpha(U_q\Vert Q)\big).
 \label{eq:condition}
\end{equation}
This is a partition of the defining sum for finite orders
different from one, the entropy chain rule at one, and a
maximum at infinity. Monotonicity and translation invariance
of \(\mathcal M_s\) complete the proof.
\end{proof}

\subsection{Two bounds for selection}
Let \(r=\log c\) and put
\begin{align}
 F_n(r)=\min_{\substack{q,\ 0\le u\le z(q)}}\max\big\{&
       -\log\pi_q+\norm{z(q)-u}_1,\notag\\
       &\cost(u)-r\big\}.\label{eq:F}
\end{align}
The minimum in \(q\) is over types. Also put
\begin{equation}
        J_q=\log\pi_q+\cost(z(q)).
\end{equation}

\begin{theorem}[Overlap and error]\label{th:sm}
For all \(r\ge0\),
\begin{align}
 F_n(r)-\log N_n&\le -\log s_n(2^r)\notag\\
                &\le F_n(r)+\kappa_n+k .
 \label{eq:overlap}
\end{align}
For every \(u>0\) one has
\begin{align}
 (1-2^{-u/2})\Pr(J_q>r+u)
   &\le e_n(2^r)\notag\\
   &\le \Pr(J_q>r-\kappa_n).
 \label{eq:quant}
\end{align}
Both upper bounds hold for \(Q_n^*\).
\end{theorem}
\begin{proof}
For an arbitrary proposal, let \(b_q\) be the mass on \(T_q\)
of \(\min(P_n,2^rQ)\). When \(b_q>0\) normalize that part
to a probability \(S\). Put \(v_i=H_S(W_i\mid W_{<i})\).
Pointwise domination and \eqref{eq:tilt} give
\begin{align}
 \norm{z(q)-v}_1&= D(S\Vert U_q)\le \log(\pi_q/b_q),
   \label{eq:typesmall}\\
 \cost(v)&\le D(S\Vert Q)\le r-\log b_q.\label{eq:typesm2}
\end{align}
Thus \(b_q\le 2^{-F_n(r)}\). Summing proves the first
bound in \eqref{eq:overlap}. Conversely choose minimizing
\(q,u\). On the selected product of segments the available
overlap is at least the smaller of the target mass there and
\(2^{r-\cost(u)-\kappa_n}\) by \eqref{eq:allocation}.
The former is at least
\(\pi_q 2^{-\norm{z(q)-u}_1-k}\), proving the second bound.

Combining \eqref{eq:typesmall} and \eqref{eq:typesm2}
by the Lipschitz property gives
\[
             J_q\le r+2\log(\pi_q/b_q).
\]
Hence on the event in the lower bound of \eqref{eq:quant},
at most the fraction \(2^{-u/2}\) of the corresponding target
mass is covered. For \(Q_n^*\), every class with
\(J_q\le r-\kappa_n\) is covered in full.
\end{proof}

\section{Limiting divergences and sampling costs}\label{sec:exponents}
From now on \(q_i\) may be any law supported by \(p_i\).
Define the compact convex set
\[
 \cD=\{(q,v):0\le v_i\le H(q_i)\text{ for every }i\}
\]
and, for \((q,v)\in\cD\), set
\begin{align}
  \arate(q,v)&=d(q)+\norm{h(q)-v}_1\notag\\
    &=\sum_i\left[-\sum_x q_i(x)\log p_i(x)-v_i\right].
 \label{eq:af}
\end{align}
This is affine on \(\cD\). The function
\(J(q)=\cost(h(q))-d(q)\) satisfies
\begin{equation}
               0\le nJ(q)-J_q\le2 B_n^0
 \label{eq:approx}
\end{equation}
on types, by \eqref{eq:type} and the Lipschitz property.

\begin{theorem}[All positive orders]\label{th:all}
The limits in \eqref{eq:introb} exist. Put \(b_1=\cost(h(p))\).
For \(1<\alpha\le\infty\), let
\(a=\alpha/(\alpha-1)\), with \(a=1\) at infinity. Then
\begin{align}
 b_\alpha&=\max_q\{\cost(h(q))-a d(q)\}\notag\\
       &=\max_{w\in\cW}\sum_i w_i H_{a/(a+w_i)}(p_i).
 \label{eq:above}
\end{align}
For \(0<\alpha<1\), let \(t=\alpha/(1-\alpha)\). Then
\begin{align}
 b_\alpha&=\min_{(q,v)\in\cD}\{t\arate(q,v)+\cost(v)\}
              \notag\\
         &=\max_{\substack{w\in\cW\\w_i\le t}}
                       \sum_i w_i H_{t/(t-w_i)}(p_i).
 \label{eq:below}
\end{align}
At \(w_i=t\) the entropy in \eqref{eq:below} is \(H_\infty\).
For every \(n\), \(B_{\alpha,n}\ge n b_\alpha\).
Both \(B_{\alpha,n}/n\) and
\(D_\alpha(P_n\Vert Q_n^*)/n\) converge uniformly in
\(0<\alpha\le\infty\) for each fixed target.
\end{theorem}
\begin{proof}
At a fixed order above one the logarithm of the sum in
\(\Psi_{\alpha,n}\), divided by \(n(\alpha-1)\), differs
from
\[
  \max_{q\ {\rm type}}\frac{\cost(z(q))+a\log\pi_q}{n}
\]
by at most \(\log N_n/(n(\alpha-1))\). The same formula
at infinity has no sum error. Below one the corresponding
expression is
\[
  \min_{q\ {\rm type}}\frac{\cost_t(z(q))-t\log\pi_q}{n}
\]
with error at most \(\log N_n/(n(1-\alpha))\). By
\eqref{eq:type}, continuity and density of types on the
supported simplices these converge to the first lines of
\eqref{eq:above} and \eqref{eq:below}. At one the expectation
of \(J_q/n\) tends to \(\cost(h(p))\) by \eqref{eq:approx}
and the law of large numbers. Theorem~\ref{th:spectral}
transfers all these limits to the optimized and universal laws.

For the second line of \eqref{eq:above} insert \eqref{eq:supp}
and maximize separately in \(q_i\). The maximizing law is
proportional to \(p_i^{a/(a+w_i)}\). In \eqref{eq:below} insert
\eqref{eq:supp} and use minimax on the compact convex sets
\(\cD,\cW\), since \eqref{eq:af} is affine. If \(w_i<t\)
one minimizes at \(v_i=H(q_i)\), then at a law proportional
to \(p_i^{t/(t-w_i)}\). If \(w_i\ge t\) one can take
\(v_i=0\) and a most probable letter, giving \(tH_\infty(p_i)\).
Lowering such a weight to \(t\) preserves this value.

For the one-shot lower bound at orders above one, the log-sum
inequality gives for any \(S\ll P_n\)
\[
 D_\alpha(P_n\Vert Q)\ge D(S\Vert Q)-aD(S\Vert P_n).
\]
This follows by Jensen under \(S\), and at infinity by
a pointwise bound. Take independent matched words with letter
laws \(q_i\) and apply \eqref{eq:tilt}. At one use \(S=P_n\).
Below one use \eqref{eq:var} with \(P_n\) in place of \(U_q\).
For any \(S\ll P_n\) let \(q_i\) be its time-averaged marginal
letter law and \(v_i=H_S(W_i\mid W_{<i})/n\). Subadditivity
and concavity of entropy give \(v_i\le H(q_i)\).
Then \(D(S\Vert P_n)=n\arate(q,v)\) exactly, and
\eqref{eq:tilt} applies again.

Finally the limiting formulas are continuous in the compact
order coordinate \(\alpha/(1+\alpha)\), extending by zero
at order zero. At one this follows from the uniform convergence
of the entropy orders to one for \(0\le w_i\le1\).
At zero use \(0\le b_\alpha\le t\sum_i H_\infty(p_i)\).
For each \(n\) the divergences are monotone in the order.
Bracketing by a finite mesh of orders, using nonnegativity
at the left endpoint, proves uniform convergence.
\end{proof}

\begin{theorem}[Selection exponents]\label{th:rates}
For \(r\ge0\) the exponent of the optimal overlap is
\begin{align}
 S(r)&=\lim_{n\to\infty}-\frac1n\log s_n(2^{nr})\notag\\
 &=\min_{(q,v)\in\cD}
             \max\{\arate(q,v),\cost(v)-r\}\notag\\
 &=\sup_{0<\alpha<1}(1-\alpha)(b_\alpha-r).
 \label{eq:sc}
\end{align}
It is positive precisely for \(r<b_1\).
For every \(E>0\),
\begin{equation}
       \price(E)=\max_{q:\ d(q)\le E} J(q).
 \label{eq:reliab}
\end{equation}
This continuous nondecreasing function extends to
\(\price(0)=b_1\), the rate for every fixed error
\(0<\delta<1\), and becomes \(b_\infty\) for sufficiently
large finite \(E\). The exponents and fixed-error rate
remain valid for \(Q_n^*\) and for fixed numbers of draws.
\end{theorem}
\begin{proof}
Use \eqref{eq:overlap} with budget \(2^{nr}\). After
division by \(n\), the first term in the maximum of
\eqref{eq:F} is precisely \(\arate(q,u/n)\). Every limiting
feasible point belongs to \(\cD\), and any point of \(\cD\)
can be approximated by types, clipping \(nv_i\) at \(z_i(q)\)
if necessary. This proves the first minimization. Write the
maximum as the maximum of the convex combination with weights
\(\alpha,1-\alpha\). Minimax applies by convexity of
\(\cost\) and affinity of \(\arate\). Using \eqref{eq:below}
and continuity at the endpoints proves the supremum formula.
The first term in the maximum can vanish only at
\(q=p,\ v=h(p)\), giving the positivity statement.

For the direct part of \eqref{eq:reliab}, put
\(E_n=E+B_n^0/n\) and spend
\[
       n\max_{d(q)\le E_n}J(q)+\kappa_n
\]
bits in the log budget. Equations \eqref{eq:approx} and
\eqref{eq:quant} cover every type with \(d(q)\le E_n\).
By \eqref{eq:type} the remaining mass is at most
\(N_n 2^{-nE_n}\le2^{-nE}\). Compactness gives the upper
limit in \eqref{eq:reliab}. Conversely take any \(q\) with
\(d(q)<E\) and approximate it by types. Each such type has
probability \(2^{-n(d(q)+o(1))}\). A fixed rate strictly
below \(J(q)\) misses a fraction tending to one of that type
by \eqref{eq:quant}, taking the slack proportional to \(n\).
This rules out the required error. A boundary point with
\(d(q)=E>0\) can be approached from the interior by mixing
each \(q_i\) with \(p_i\). Convexity of relative entropy
gives strict slack. This also gives left continuity, and
compactness gives right continuity, including at zero.
The unconstrained maximum equals \(b_\infty\) by
\eqref{eq:above} and is attained at a finite divergence.

For fixed error the strong converse and the direct part for
arbitrarily small positive \(E\) give the stated rate.
For a deterministic budget \(\ceil{2^{nr}}\), the lower
bound on the overlap in \eqref{eq:fixs} loses at most a
constant factor by taking \(c=2^{nr}\). The reverse bound
uses \(M\le2^{nr+1}\) and continuity of \(S\). For exponentially
small error, choose \(E'>E\) and an expected budget for
\(2^{-nE'}\). Truncation with \(M=\ceil{n(E'+1)c}\)
suffices by \eqref{eq:fix}. Let \(E'\downarrow E\).
For fixed error use any smaller fixed tolerance before
truncating. All achievability arguments use \(Q_n^*\).
\end{proof}

\subsection{What the transform retains}
With the convention \(1+1/0=\infty\), \eqref{eq:above}
and \eqref{eq:reliab} imply
\begin{align}
 b_{1+1/\lambda}
    &=\sup_{E\ge0}\{\price(E)-\lambda E\},\quad \lambda\ge0,
                 \label{eq:fenchel}\\
 \overline{\price}(E)
    &=\inf_{\lambda\ge0}\{b_{1+1/\lambda}+\lambda E\}.
                 \label{eq:hull}
\end{align}
The second line is the least concave majorant on
\([0,\infty)\). Indeed \(\price\) is continuous and eventually
constant, so supporting lines of its closed concave envelope
have nonnegative slopes, with one-sided limits allowed at
zero. Equivalently, take the upper boundary of the convex hull
of its hypograph on an interval containing the plateau and
extend horizontally. Each such line is priced by
\eqref{eq:fenchel}. No general interchange of the constrained
maximum over types with a minimization over \(\lambda\)
is justified. The next section exhibits its effect.

\section{Identical spectra, different costs}\label{sec:example}
We prove Theorem~\ref{th:separation}. In this section all
statements about network I or II refer to the same fourteen
\emph{labeled} binary records in the theorem. Grouping the
records by cut only describes which inputs are available.
For convenience the counts are displayed in Table~\ref{tab:bits}.

\begin{table}[t]
\centering
\caption{Numbers of biased and fair records on each cut}
\label{tab:bits}
\begin{tabular}{lccc}
\toprule
 & \(1\mid23\) & \(2\mid13\) & \(3\mid12\)\\
\midrule
Network I  & \(8,0\)& \(4,1\)& \(0,1\)\\
Network II & \(8,0\)& \(3,1\)& \(1,1\)\\
\bottomrule
\end{tabular}
\end{table}

\subsection{Above order one}
For \(\lambda\ge0\) let
\[
 f(\lambda)=H_{(1+\lambda)/(2+\lambda)}(p),\qquad
 g(\lambda)=f(1+2\lambda).
\]
Both are nonincreasing with limit \(H(p)\). The four linear
forms in \eqref{eq:singletons} give four branches in
\eqref{eq:above}. For network I the first cut, the second
cut and the total constraint contribute
\begin{align*}
  A(\lambda)&=8 f(\lambda),\quad
  B(\lambda)=1+4 f(\lambda),\\
  G(\lambda)&=1+6 g(\lambda).
\end{align*}
The third cut contributes just one. Hence the spectrum
\(b_{1+1/\lambda}\) is \(\max\{A,B,G\}\). In network II
only the last two individual cuts change, to \(1+3f\) and
\(1+f\).

We claim \(B\le\max(A,G)\) everywhere. Through
\(\lambda=1/5\), use \(f(1/5)>0.2507\) to get \(A>B\).
For \(\lambda\ge1/5\), take consecutive nodes \(a,b\)
from the following list, the final node denoting a limit,
\[
\begin{gathered}
 0.20,\ 0.23,\ 0.27,\ 0.33,\ 0.40,\ 0.50,\ 0.65,\\
 0.85,\ 1.20,\ 1.80,\ 3,\ 5,\ \infty .
\end{gathered}
\]
For each of the twelve intervals,
\(6g(b)-4f(a)>0.0006\). By monotonicity
\(G(\lambda)>B(\lambda)\) throughout that interval.
Section~\ref{sec:arithmetic} gives reproducible bounds on these
elementary constants. Thus both networks have the same
upper-order spectrum, including infinity.

\subsection{At and below order one}
At one, \(H(p)<0.093\) implies that the total constraint is
active for both networks. For orders below one use
\(t=\alpha/(1-\alpha)\). Each weight vector in \(\cW\)
lies in the downward closure of the convex hull of the three
cut indicators and \(\one/2\). Indeed this set has the
support function \eqref{eq:singletons} on nonnegative vectors,
which determines a downward closed convex set within the box.
If \(t\le1/2\), the vector \(t\one\) is feasible in
\eqref{eq:below} and maximizes the coordinatewise nondecreasing
objective. For \(t>1/2\) we show that \(\one/2\) maximizes it.

For a letter law \(p_i\), the summand of \eqref{eq:below}
on \(0\le w_i\le t\) is the concave function
\[
     \min_{q_i}\{w_i H(q_i)+t D(q_i\Vert p_i)\}.
\]
An upper supporting slope at \(w_i=1/2\) is the entropy of
the minimizing law, proportional to \(p_i^{t/(t-1/2)}\).
It is one for each fair bit and a common \(h\in[0,H(p)]\)
for each biased bit. In network I the three sums of these
slopes are \(8h,1+4h,1\), and in network II they are
\(8h,1+3h,1+h\). Each is bounded by the half total
\(1+6h\), because \(h<1/2\). The supporting linear form
is therefore maximized at \(\one/2\) even over the full
weight set. The common values below order one are
\[
 b_\alpha=
 \begin{cases}
 t(2+12H_\infty(p)),&t\le1/2,\\
 1+6H_{t/(t-1/2)}(p),&t>1/2 .
 \end{cases}
\]
This proves equality on the remaining continuum of orders.

\subsection{A hard constraint on the probability of a type}
A linear form \(w\) in \eqref{eq:singletons} contributes
\(\max_{d(q)\le E}\{w^\top h(q)-d(q)\}\)
to \eqref{eq:reliab}. The unconstrained maximizer has
letter laws proportional to \(p_i^{1/(1+w_i)}\).
For the total constraint it uses
\(12D(p^{[2/3]}\Vert p)<0.59206\) bits of divergence, where
\(p^{[s]}(x)=p(x)^s/\sum_y p(y)^s\). For the second cut
of network I it uses \(4D(p^{[1/2]}\Vert p)<0.72839\).
Both constraints can therefore attain their unrestricted
values \(G(0)\) and \(B(0)\) at \(E=0.73\).
The first cut is bounded above in both problems by
\(A(1/2)+E/2\), by charging the multiplier \(1/2\) on the
constraint. In network II the other individual cuts are at
most \(1+3f(0)\). The comparisons are
\begin{align*}
 1+3f(0)&<1.846,\qquad A(1/2)+E/2<2.11379,\\
 2.114927406&<G(0)<2.114927407,\\
 2.126914626&<B(0)<2.126914627.
\end{align*}
These prove \eqref{eq:pricei} and \eqref{eq:priceii}.
Bounding the difference directly gives the interval of
Theorem~\ref{th:separation}.

In fact the common concave majorant is strictly above
\emph{both} answers. At \(E=0.60\) both networks attain
at least \(G(0)\). At \(E=1.46\) they attain at least
\(A(0)\) because \(8D(p^{[1/2]}\Vert p)<1.46\).
The chord at \(0.73\) is bounded below by
\begin{equation}
       G(0)+\frac{13}{86}(A(0)-G(0))>2.135924 .
 \label{eq:chord}
\end{equation}
Figure~\ref{fig:gap} illustrates this strict inequality.

\begin{figure}[t]
\centering
\begingroup\setlength{\unitlength}{1pt}\footnotesize
\begin{picture}(244,160)
\color{navy}
\put(28.00,23.00){\makebox(0,0)[r]{$2.10$}}
{\color{grid}\linethickness{0.35pt}\polyline
(32.00,23.00)(238.00,23.00)%
}%
\put(28.00,44.82){\makebox(0,0)[r]{$2.11$}}
{\color{grid}\linethickness{0.35pt}\polyline
(32.00,44.82)(238.00,44.82)%
}%
\put(28.00,66.64){\makebox(0,0)[r]{$2.12$}}
{\color{grid}\linethickness{0.35pt}\polyline
(32.00,66.64)(238.00,66.64)%
}%
\put(28.00,88.45){\makebox(0,0)[r]{$2.13$}}
{\color{grid}\linethickness{0.35pt}\polyline
(32.00,88.45)(238.00,88.45)%
}%
\put(28.00,110.27){\makebox(0,0)[r]{$2.14$}}
{\color{grid}\linethickness{0.35pt}\polyline
(32.00,110.27)(238.00,110.27)%
}%
\put(28.00,132.09){\makebox(0,0)[r]{$2.15$}}
{\color{grid}\linethickness{0.35pt}\polyline
(32.00,132.09)(238.00,132.09)%
}%
\put(32.00,14.00){\makebox(0,0)[]{$0.48$}}
{\color{grid}\linethickness{0.35pt}\polyline
(32.00,23.00)(32.00,143.00)%
}%
\put(68.35,14.00){\makebox(0,0)[]{$0.54$}}
{\color{grid}\linethickness{0.35pt}\polyline
(68.35,23.00)(68.35,143.00)%
}%
\put(104.71,14.00){\makebox(0,0)[]{$0.60$}}
{\color{grid}\linethickness{0.35pt}\polyline
(104.71,23.00)(104.71,143.00)%
}%
\put(141.06,14.00){\makebox(0,0)[]{$0.66$}}
{\color{grid}\linethickness{0.35pt}\polyline
(141.06,23.00)(141.06,143.00)%
}%
\put(183.47,14.00){\makebox(0,0)[]{$0.73$}}
{\color{grid}\linethickness{0.35pt}\polyline
(183.47,23.00)(183.47,143.00)%
}%
\put(213.76,14.00){\makebox(0,0)[]{$0.78$}}
{\color{grid}\linethickness{0.35pt}\polyline
(213.76,23.00)(213.76,143.00)%
}%
\put(238.00,14.00){\makebox(0,0)[]{$0.82$}}
{\color{grid}\linethickness{0.35pt}\polyline
(238.00,23.00)(238.00,143.00)%
}%
\put(32.00,153.00){\makebox(0,0)[l]{Cost (bits per time step)}}
\put(134.00,2.00){\makebox(0,0)[]{Error exponent $E$}}
{\color{navy}\linethickness{0.60pt}\polyline
(32.00,143.00)(32.00,23.00)(238.00,23.00)%
}%
{\color{navy}\linethickness{1.35pt}\polyline
(32.00,42.82)(33.51,43.42)(35.03,43.99)(36.54,44.55)(38.06,45.10)(39.57,45.63)%
(41.09,46.14)(42.60,46.64)(44.12,47.13)(45.63,47.60)(47.15,48.05)(48.66,48.50)%
(50.18,48.92)(51.69,49.34)(53.21,49.73)(54.72,50.12)(56.24,50.49)(57.75,50.85)%
(59.26,51.19)(60.78,51.52)(62.29,51.83)(63.81,52.14)(65.32,52.43)(66.84,52.70)%
(68.35,52.96)(69.87,53.21)(71.38,53.45)(72.90,53.67)(74.41,53.88)(75.93,54.08)%
(77.44,54.27)(78.96,54.44)(80.47,54.60)(81.99,54.90)(83.50,55.75)(85.01,56.59)%
(86.53,57.41)(88.04,58.21)(89.56,59.01)(91.07,59.78)(92.59,60.54)(94.10,61.29)%
(95.62,62.02)(97.13,62.74)(98.65,63.44)(100.16,64.13)(101.68,64.80)(103.19,65.46)%
(104.71,66.10)(106.22,66.73)(107.74,67.35)(109.25,67.95)(110.76,68.54)(112.28,69.11)%
(113.79,69.67)(115.31,70.22)(116.82,70.75)(118.34,71.27)(119.85,71.77)(121.37,72.27)%
(122.88,72.74)(124.40,73.21)(125.91,73.66)(127.43,74.10)(128.94,74.53)(130.46,74.94)%
(131.97,75.34)(133.49,75.73)(135.00,76.10)(136.51,76.46)(138.03,76.81)(139.54,77.15)%
(141.06,77.47)(142.57,77.79)(144.09,78.09)(145.60,78.37)(147.12,78.65)(148.63,78.91)%
(150.15,79.16)(151.66,79.40)(153.18,79.62)(154.69,79.84)(156.21,80.04)(157.72,80.23)%
(159.24,80.41)(160.75,80.58)(162.26,80.73)(163.78,80.88)(165.29,81.01)(166.81,81.13)%
(168.32,81.24)(169.84,81.34)(171.35,81.43)(172.87,81.50)(174.38,81.57)(175.90,81.62)%
(177.41,81.66)(178.93,81.69)(180.44,81.71)(181.96,81.72)(183.47,81.72)(184.99,81.72)%
(186.50,81.72)(188.01,81.72)(189.53,81.72)(191.04,81.72)(192.56,81.72)(194.07,81.72)%
(195.59,81.72)(197.10,81.72)(198.62,81.72)(200.13,81.72)(201.65,81.72)(203.16,83.07)%
(204.68,85.40)(206.19,87.71)(207.71,90.01)(209.22,92.30)(210.74,94.58)(212.25,96.84)%
(213.76,99.09)(215.28,101.32)(216.79,103.54)(218.31,105.75)(219.82,107.95)(221.34,110.14)%
(222.85,112.31)(224.37,114.47)(225.88,116.61)(227.40,118.75)(228.91,120.87)(230.43,122.98)%
(231.94,125.07)(233.46,127.16)(234.97,129.23)(236.49,131.29)(238.00,133.33)%
}%
{\color{rust}\linethickness{1.45pt}\polyline
(32.00,42.82)(33.51,43.42)(35.03,43.99)%
}%
{\color{rust}\linethickness{1.45pt}\polyline
(38.06,45.10)(39.57,45.63)(41.09,46.14)%
}%
{\color{rust}\linethickness{1.45pt}\polyline
(44.12,47.13)(45.63,47.60)(47.15,48.05)%
}%
{\color{rust}\linethickness{1.45pt}\polyline
(50.18,48.92)(51.69,49.34)(53.21,49.73)%
}%
{\color{rust}\linethickness{1.45pt}\polyline
(56.24,50.49)(57.75,50.85)(59.26,51.19)%
}%
{\color{rust}\linethickness{1.45pt}\polyline
(62.29,51.83)(63.81,52.14)(65.32,52.43)%
}%
{\color{rust}\linethickness{1.45pt}\polyline
(68.35,52.96)(69.87,53.21)(71.38,53.45)%
}%
{\color{rust}\linethickness{1.45pt}\polyline
(74.41,53.88)(75.93,54.08)(77.44,54.27)%
}%
{\color{rust}\linethickness{1.45pt}\polyline
(80.47,54.60)(81.99,54.75)(83.50,54.88)%
}%
{\color{rust}\linethickness{1.45pt}\polyline
(86.53,55.11)(88.04,55.21)(89.56,55.30)%
}%
{\color{rust}\linethickness{1.45pt}\polyline
(92.59,55.43)(94.10,55.48)(95.62,55.52)%
}%
{\color{rust}\linethickness{1.45pt}\polyline
(98.65,55.56)(100.16,55.57)(101.68,55.57)%
}%
{\color{rust}\linethickness{1.45pt}\polyline
(104.71,55.57)(106.22,55.57)(107.74,55.57)%
}%
{\color{rust}\linethickness{1.45pt}\polyline
(110.76,55.57)(112.28,55.57)(113.79,55.57)%
}%
{\color{rust}\linethickness{1.45pt}\polyline
(116.82,55.57)(118.34,55.57)(119.85,55.57)%
}%
{\color{rust}\linethickness{1.45pt}\polyline
(122.88,55.57)(124.40,55.57)(125.91,55.57)%
}%
{\color{rust}\linethickness{1.45pt}\polyline
(128.94,55.57)(130.46,55.57)(131.97,55.57)%
}%
{\color{rust}\linethickness{1.45pt}\polyline
(135.00,55.57)(136.51,55.57)(138.03,55.57)%
}%
{\color{rust}\linethickness{1.45pt}\polyline
(141.06,55.57)(142.57,55.57)(144.09,55.57)%
}%
{\color{rust}\linethickness{1.45pt}\polyline
(147.12,55.57)(148.63,55.57)(150.15,55.57)%
}%
{\color{rust}\linethickness{1.45pt}\polyline
(153.18,55.57)(154.69,55.57)(156.21,55.57)%
}%
{\color{rust}\linethickness{1.45pt}\polyline
(159.24,55.57)(160.75,55.57)(162.26,55.57)%
}%
{\color{rust}\linethickness{1.45pt}\polyline
(165.29,55.57)(166.81,55.57)(168.32,55.57)%
}%
{\color{rust}\linethickness{1.45pt}\polyline
(171.35,55.57)(172.87,55.57)(174.38,55.57)%
}%
{\color{rust}\linethickness{1.45pt}\polyline
(177.41,55.57)(178.93,55.57)(180.44,55.57)%
}%
{\color{rust}\linethickness{1.45pt}\polyline
(183.47,55.57)(184.99,55.57)(186.50,56.55)%
}%
{\color{rust}\linethickness{1.45pt}\polyline
(189.53,61.50)(191.04,63.95)(192.56,66.39)%
}%
{\color{rust}\linethickness{1.45pt}\polyline
(195.59,71.22)(197.10,73.62)(198.62,76.00)%
}%
{\color{rust}\linethickness{1.45pt}\polyline
(201.65,80.73)(203.16,83.07)(204.68,85.40)%
}%
{\color{rust}\linethickness{1.45pt}\polyline
(207.71,90.01)(209.22,92.30)(210.74,94.58)%
}%
{\color{rust}\linethickness{1.45pt}\polyline
(213.76,99.09)(215.28,101.32)(216.79,103.54)%
}%
{\color{rust}\linethickness{1.45pt}\polyline
(219.82,107.95)(221.34,110.14)(222.85,112.31)%
}%
{\color{rust}\linethickness{1.45pt}\polyline
(225.88,116.61)(227.40,118.75)(228.91,120.87)%
}%
{\color{rust}\linethickness{1.45pt}\polyline
(231.94,125.07)(233.46,127.16)(234.97,129.23)%
}%
{\color{teal}\linethickness{0.90pt}\polyline
(104.71,55.57)(105.96,56.30)%
}%
{\color{teal}\linethickness{0.90pt}\polyline
(107.74,57.33)(108.99,58.06)%
}%
{\color{teal}\linethickness{0.90pt}\polyline
(110.76,59.09)(112.02,59.82)%
}%
{\color{teal}\linethickness{0.90pt}\polyline
(113.79,60.85)(115.05,61.59)%
}%
{\color{teal}\linethickness{0.90pt}\polyline
(116.82,62.62)(118.08,63.35)%
}%
{\color{teal}\linethickness{0.90pt}\polyline
(119.85,64.38)(121.11,65.11)%
}%
{\color{teal}\linethickness{0.90pt}\polyline
(122.88,66.14)(124.14,66.87)%
}%
{\color{teal}\linethickness{0.90pt}\polyline
(125.91,67.90)(127.17,68.63)%
}%
{\color{teal}\linethickness{0.90pt}\polyline
(128.94,69.66)(130.20,70.40)%
}%
{\color{teal}\linethickness{0.90pt}\polyline
(131.97,71.43)(133.23,72.16)%
}%
{\color{teal}\linethickness{0.90pt}\polyline
(135.00,73.19)(136.26,73.92)%
}%
{\color{teal}\linethickness{0.90pt}\polyline
(138.03,74.95)(139.29,75.68)%
}%
{\color{teal}\linethickness{0.90pt}\polyline
(141.06,76.71)(142.32,77.44)%
}%
{\color{teal}\linethickness{0.90pt}\polyline
(144.09,78.47)(145.35,79.21)%
}%
{\color{teal}\linethickness{0.90pt}\polyline
(147.12,80.24)(148.37,80.97)%
}%
{\color{teal}\linethickness{0.90pt}\polyline
(150.15,82.00)(151.40,82.73)%
}%
{\color{teal}\linethickness{0.90pt}\polyline
(153.18,83.76)(154.43,84.49)%
}%
{\color{teal}\linethickness{0.90pt}\polyline
(156.21,85.52)(157.46,86.25)%
}%
{\color{teal}\linethickness{0.90pt}\polyline
(159.24,87.28)(160.49,88.02)%
}%
{\color{teal}\linethickness{0.90pt}\polyline
(162.26,89.05)(163.52,89.78)%
}%
{\color{teal}\linethickness{0.90pt}\polyline
(165.29,90.81)(166.55,91.54)%
}%
{\color{teal}\linethickness{0.90pt}\polyline
(168.32,92.57)(169.58,93.30)%
}%
{\color{teal}\linethickness{0.90pt}\polyline
(171.35,94.33)(172.61,95.06)%
}%
{\color{teal}\linethickness{0.90pt}\polyline
(174.38,96.09)(175.64,96.83)%
}%
{\color{teal}\linethickness{0.90pt}\polyline
(177.41,97.86)(178.67,98.59)%
}%
{\color{teal}\linethickness{0.90pt}\polyline
(180.44,99.62)(181.70,100.35)%
}%
{\color{teal}\linethickness{0.90pt}\polyline
(183.47,101.38)(184.73,102.11)%
}%
{\color{teal}\linethickness{0.90pt}\polyline
(186.50,103.14)(187.76,103.87)%
}%
{\color{teal}\linethickness{0.90pt}\polyline
(189.53,104.90)(190.79,105.64)%
}%
{\color{teal}\linethickness{0.90pt}\polyline
(192.56,106.67)(193.82,107.40)%
}%
{\color{teal}\linethickness{0.90pt}\polyline
(195.59,108.43)(196.85,109.16)%
}%
{\color{teal}\linethickness{0.90pt}\polyline
(198.62,110.19)(199.87,110.92)%
}%
{\color{teal}\linethickness{0.90pt}\polyline
(201.65,111.95)(202.90,112.68)%
}%
{\color{teal}\linethickness{0.90pt}\polyline
(204.68,113.71)(205.93,114.45)%
}%
{\color{teal}\linethickness{0.90pt}\polyline
(207.71,115.48)(208.96,116.21)%
}%
{\color{teal}\linethickness{0.90pt}\polyline
(210.74,117.24)(211.99,117.97)%
}%
{\color{teal}\linethickness{0.90pt}\polyline
(213.76,119.00)(215.02,119.73)%
}%
{\color{teal}\linethickness{0.90pt}\polyline
(216.79,120.76)(218.05,121.49)%
}%
{\color{teal}\linethickness{0.90pt}\polyline
(219.82,122.52)(221.08,123.25)%
}%
{\color{teal}\linethickness{0.90pt}\polyline
(222.85,124.29)(224.11,125.02)%
}%
{\color{teal}\linethickness{0.90pt}\polyline
(225.88,126.05)(227.14,126.78)%
}%
{\color{teal}\linethickness{0.90pt}\polyline
(228.91,127.81)(230.17,128.54)%
}%
{\color{teal}\linethickness{0.90pt}\polyline
(231.94,129.57)(233.20,130.30)%
}%
{\color{teal}\linethickness{0.90pt}\polyline
(234.97,131.33)(236.23,132.06)%
}%
\put(183.47,81.72){\color{navy}\circle*{3.0}}
\put(183.47,55.57){\color{rust}\circle*{3.0}}
\put(183.47,101.38){\color{teal}\circle*{3.0}}
\put(110.76,74.27){\makebox(0,0)[]{\color{navy}I}}
\put(135.00,44.82){\makebox(0,0)[]{\color{rust}II}}
\put(189.53,123.36){\makebox(0,0)[r]{\color{teal}Chord}}
{\color{teal}\linethickness{0.50pt}\polyline
(185.29,117.91)(191.35,107.22)%
}%
\end{picture}\endgroup
\caption{A change of active cut. The solid and dashed curves are
the constrained costs for networks I and II. The dotted line is
the chord in \eqref{eq:chord}, a lower bound on the common concave
majorant. Dots mark the three values at \(E=0.73\).}
\label{fig:gap}
\end{figure}

\subsection{Certifying the comparisons}\label{sec:arithmetic}
All comparisons above use only rational arithmetic and
monotonicity. For \(s=a/b\in(0,1)\), bracket \(u=84^s\)
by successive multiples of \(2^{-56}\) using integer
\(b\)th powers. Then
\begin{align*}
 H_s(p)&=\frac{\log(1+u)-s\log85}{1-s},\\
 D(p^{[s]}\Vert p)&=\log85-\log(1+u)
                  +(s-1)\frac{u}{1+u}\log84 .
\end{align*}
For entropy at one use \(\log85-(84/85)\log84\).
Reduce every log argument by powers of two to \(1\le x\le2\)
and use \(z=(x-1)/(x+1)\). The natural logarithm of \(x\)
lies between
\[
  2\sum_{j=0}^{23}\frac{z^{2j+1}}{2j+1}
  \quad\text{and that sum plus}\quad
       \frac{2z^{49}}{49(1-z^2)} .
\]
Divide by the corresponding interval for the natural
logarithm of two. The smallest lower bound among the
twelve intervals, attained between \(0.27\) and \(0.33\),
exceeds \(0.00060110\). The supplemental program
\texttt{certificate.py} implements these instructions with
outward rounding only at display time. The comparison over all
orders uses no numerical optimization.

\section{The complete list of cuts}\label{sec:complete}
Suppose there are \(d+1\) sources and one record on every
unordered nontrivial cut. Thus \(k=N_d\), where \(N_j=2^j-1\).
Let all record laws equal a common \(p\). The rank bounds need
not have been solved at every rate vector for the following
evaluation.

\begin{theorem}\label{th:complete}
For \(0<\alpha<1\), with \(t=\alpha/(1-\alpha)\),
\begin{equation}
 b_\alpha=
 \begin{cases}
 N_d t H_\infty(p),& t\le1/d,\\[2pt]
 (N_d/d) H_{dt/(dt-1)}(p),&t>1/d .
 \end{cases}
 \label{eq:complow}
\end{equation}
The first formula holds without an asymptotic error,
\(B_{\alpha,n}=n b_\alpha\).
At one \(b_1=(N_d/d)H(p)\). For \(1<\alpha\le\infty\)
let \(a=\alpha/(\alpha-1)\), with \(a=1\) at infinity.
Then
\begin{align}
 b_\alpha&=\max_{1\le j\le d}
       \frac{N_j}{j}H_{aj/(aj+1)}(p),\label{eq:comphi}\\
 \price(E)&=\max_{1\le j\le d}N_j
     \max_{u:\ D(u\Vert p)\le E/N_j}
       \left\{\frac{H(u)}{j}-D(u\Vert p)\right\}.
 \label{eq:compr}
\end{align}
The inner law is on the alphabet of one record.
\end{theorem}
\begin{proof}
The distinct incidence rows are the nonzero binary vectors
of length \(d\). A sublist of rank \(j\) contains at most
\(N_j\) rows since projection to \(j\) suitable coordinates
is injective on its span. For each \(j\) take every nonzero
row supported on the first \(j\) coordinates. These \(N_j\)
rows have rank \(j\) and exactly \(j+1\) distinct columns.
Thus \(\cost(\one)=N_d/d\) by \eqref{eq:rank}, since
\(N_j/j\) increases with \(j\). The lower bound for the
full set also places \(\one/d\) in \(\cW\).

For \(t\le1/d\), the vector \(t\one\) attains the maximum
in \eqref{eq:below} by monotonicity. A proposal concentrated
on a most probable matching word attains that value per
letter exactly. For \(t>1/d\), the concavity in each weight
used in Section~\ref{sec:example} and
\(\sum_i w_i\le N_d/d\) show by Jensen's inequality that
\(\one/d\) is optimal. This proves \eqref{eq:complow}.

Above one, replacing \(\cost\) by \(\tau\) in
\eqref{eq:above} bounds the result by the maximum over
sublists of rank \(j\) of \(|F| H_{aj/(aj+1)}(p)/j\).
The \(N_j\) rows just exhibited attain the bound through
\(\ell\). In \eqref{eq:reliab}, for a fixed sublist use
the mean of its letter laws. This raises the sum of their
entropies and lowers the sum of divergences. Set all other
laws to \(p\). Increasing the number of records of that
rank can only increase the constrained optimum, as one can
append records at law \(p\) before averaging. The same
\(N_j\) rows therefore prove \eqref{eq:compr}.
\end{proof}

The inner maximum in \eqref{eq:compr} uses \(p^{[s]}\) with
\(j/(j+1)\le s\le1\). Use \(s=j/(j+1)\) if the resulting
divergence is feasible and otherwise choose \(s\) to exhaust
the budget. Indeed maximizing after charging \(\lambda\ge0\)
on divergence gives \(s=j(1+\lambda)/(1+j(1+\lambda))\).
Continuity gives the required value, and the resulting
upper bound is attained. For uniform \(p\) the maximizing law is \(p\)
throughout. For any law with at least two supported letters
and \(1/(d+1)<\alpha<1\), the modal proposal costs
strictly more than the optimum. Indeed
\(H_s(p)<sH_\infty(p)/(s-1)\) for every finite \(s>1\),
by retaining just the largest term in the sum of powers.
Use \(s=dt/(dt-1)\) in \eqref{eq:complow}.

\section{A second-order law at active constraints}\label{sec:normal}
We next examine a range of orders that coalesce at one.
Assume \(\cost=\tau\), as in \eqref{eq:singletons}. More
generally the argument only requires a logarithmic error
in Lemma~\ref{lem:alloc} and a finite maximum of linear
forms for \(\cost\) near \(h(p)\). Write the finite active
set of coefficients as
\[
 \mathcal A=\{w:w^\top h(p)=b_1,\ 
                  w\ \text{one of the defining forms}\}.
\]
For \(\tau\) these forms are \(\one_F/d(F)\).
Use independent \(G_i\sim N(0,V_i)\) with
\(V_i=\Var_{p_i}(-\log p_i(X))\), allowing variance zero.
Define
\[
                     Z=\max_{w\in\mathcal A} w^\top G.
\]

\begin{theorem}[Two critical scales]\label{th:clt}
At every continuity point \(x\) of the distribution of \(Z\),
for nonnegative log budgets \(r_n=nb_1+\sqrt n\,x\),
\begin{equation}
          e_n(2^{r_n})\longrightarrow\Pr(Z>x).
 \label{eq:clt}
\end{equation}
If all active forms have positive variance, every
\(0<\delta<1\) satisfies
\begin{equation}
 \log c_n(\delta)=n b_1+\sqrt n\,F_Z^{-1}(1-\delta)
                           +O(\log(n+1)).
 \label{eq:quantile}
\end{equation}
Both statements hold also with a deterministic budget, rounding
up to an integer. For every fixed real \(s\), including zero,
\begin{equation}
 \lim_{n\to\infty}
 \frac{B_{1+s/\sqrt n,n}-n b_1}{\sqrt n}
                =\mathcal M_s(Z).
 \label{eq:soft}
\end{equation}
The same limits hold for \(Q_n^*\).
\end{theorem}
\begin{proof}
Let \(Y_{n,i}\) be the centered sum of the \(n\) letter
self-informations for record \(i\), divided by \(\sqrt n\).
These variables are independent across \(i\). For each type
\[
 nH(q_i)=nH(p_i)+\sqrt n\,Y_{n,i}-nD(q_i\Vert p_i).
\]
Thus by \eqref{eq:approx}, except on an event of probability
\(O(n^{-2})\),
\begin{equation}
 J_q=n b_1+\sqrt n\max_{w\in\mathcal A}w^\top Y_n
                          +O(\log(n+1)).
 \label{eq:active}
\end{equation}
Indeed \(nd(q)>B_n^0+2\log(n+1)\) has probability at most
\((n+1)^{-2}\) by the type bound. On the remaining types,
\(q\) approaches \(p\) uniformly, so every strictly inactive
form is eventually excluded. All weights have coordinates
in \([0,1]\). The central limit theorem and
\eqref{eq:quant} with \(u=4\log(n+1)\) give \eqref{eq:clt}.

For \eqref{eq:quantile}, the event
\(\max_{w\in\mathcal A} w^\top Y_n\le x\) is a lower set
in every coordinate. Replace each nonconstant coordinate in
turn by its independent normal limit. Conditional on the
other coordinates this tests a half-line, so the scalar
Berry--Esseen bound gives a uniform \(O(n^{-1/2})\) error
after all replacements. Nondegenerate active forms give a
bounded density for the maximum by a union bound on small
intervals. Its distribution also grows at least linearly on
a neighborhood of every finite quantile. To see this, discard
constant coordinates, and condition the Gaussian vector on its
orthogonal projection perpendicular to the all-ones direction.
Along the remaining scalar direction every active slope is
bounded above and bounded away from zero. On a bounded set of
projections of positive probability, the scalar preimages of
a compact interval are bounded, and the conditional normal
density has a positive lower bound there. This also proves
strict increase. Now \eqref{eq:active} and \eqref{eq:quant}
give \eqref{eq:quantile} by bracketing the quantile with a
sufficiently large multiple of \(\log(n+1)\) in the log
budget. Truncation in \eqref{eq:fix} with \(M/c\ge n\)
has negligible error and logarithmic cost, proving the
deterministic-budget statements.

For \eqref{eq:soft} use Theorem~\ref{th:spectral}, since
\(1+s/\sqrt n\ge1/2\) eventually. The random variable
\((J_q-nb_1)/\sqrt n\) converges in law to \(Z\).
Its exponential moments at every fixed real parameter
are uniformly integrable. In fact its absolute value
is at most
\[
 \sum_i|Y_{n,i}|+2\sqrt n\,d(q)+2B_n^0/\sqrt n
\]
by \eqref{eq:approx} and Lipschitz continuity. The bounded
independent letter terms give uniform exponential moments
of the first sum. For the second, integrate the bound
\(\Pr(nd(q)>B_n^0+u)\le2^{-u}\), using any fixed
parameter and all sufficiently large \(n\). Apply
Cauchy--Schwarz with twice the desired parameters.
Taking moments in \eqref{eq:specfinite}, including the
first moment for \(s=0\), proves the limit.
\end{proof}

\begin{example}[A non-Gaussian transition]\label{ex:58}
Use three singleton cuts and a nonuniform binary law \(p\)
of full support. Let the first record have letter law
\(p\otimes p\) and the other two have law \(p\) each.
The active forms are the first coordinate and the half total.
Thus
\[
    Z=\max\{G_1,(G_1+G_2+G_3)/2\}.
\]
The variables \(G_1,G_2+G_3\) are independent normals of equal
positive variance. The event \(Z\le0\) has angular measure
\(3\pi/4\) in their plane, hence probability \(3/8\).
At the first-order budget the limiting error is \(5/8\).
Also \(\mathcal M_0(Z)=\E Z>0\), so even the minimum
relative entropy exceeds its leading term by order
\(\sqrt n\) at this tie.
\end{example}

\section{Discussion}
The selector can turn a rare set of matching proposals into a
sample with controlled error. Uniform control on each type
class identifies which records are expensive on that set.
A scalar price on atypicality can remove some of these
constraints from every optimized divergence curve. The lost
information is operationally relevant even with three sources.

Two limitations concern the network description. The formula
\eqref{eq:cdef} does not bound auxiliary alphabet sizes, and
we do not know whether the upper rank bound always coincides
with it. A quantitative version of Lemma~\ref{lem:uniform}
with sub-\(\sqrt n\) overhead would extend the critical-scale
analysis beyond the cases covered here. A separate question
is the implementation cost of the selector. The results price
the number of attempts and allow unconstrained inspection of
the full proposals.

\section*{Acknowledgment}
OpenAI Codex was used throughout all sections of this
article to develop the proofs, search for the example,
write and revise the text, identify related literature, and
produce the figure and supplemental code. It was also used
to run the numerical and symbolic checks. The supplemental files \texttt{certificate.py}
and \texttt{curves.py} check the inequalities in
Section~\ref{sec:example} and reproduce the plotted curves,
respectively. The additional file \texttt{examples.py}
checks finite thinning and pairing examples and the angular
probability in Example~\ref{ex:58}. The general results rely
on the proofs in the text.

\end{document}